\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\diamond}
\newcommand{\Z}{\mathbb{Z}}

\title{Non-existence of universal partial cycles for small window lengths}
\author{Bal\'azs Pej\'o\\[2pt] {\small CrySyS Lab, Budapest University of Technology and Economics, Budapest, Hungary}\\ {\small\texttt{pejo@crysys.hu}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A universal partial cycle (upcycle) for $A^n$, where $A$ is an alphabet of $a$ letters, is a cyclic word over $A\cup\{\D\}$ in which every word of length $n$ is covered by exactly one window of length $n$, the wildcard $\D$ standing for any letter; every window holds the same number $d$ of wildcards, the diamondicity. We prove two non-existence results. First, for every $a\ge2$ there is no upcycle with $(n,d)\in\{(6,2),(7,3),(8,3),(9,4),(10,4),(10,5),(11,5),(12,6)\}$. The proof is a finite case analysis around the window that covers a constant word, with two tests proved sound and a certificate for each case that a short program checks without search. This lowers the bound $d\le D(n)-1$ of Fillmore, Goeckner, Kirsch, Martin and McGinnis by one for $6\le n\le12$ and by two for $n=10$. Second, there is no upcycle with $(n,a,d)=(9,3,3)$ or $(5,5,1)$. Both cases are reduced to propositional formulas whose unsatisfiability is certified by proofs that pass an independent checker. Consequently every nontrivial upcycle over an alphabet of odd size has length at least $2187$. The case $(5,5,1)$ and the binary case of $(n,d)=(8,3)$ were also excluded by Budnitz.
\end{abstract}



\section{Introduction}

Let $A=\{0,1,\dots,a-1\}$ with $a\ge2$, and let $\D\notin A$ be a wildcard. A partial word $x=x_0\cdots x_{n-1}$ over $A\cup\{\D\}$ \emph{covers} a word $w\in A^n$ if $x_j=w_j$ whenever $x_j\in A$. A \emph{universal partial cycle}, or \emph{upcycle}, for $A^n$ is a cyclic partial word $u=(u_0\cdots u_{L-1})$ such that every word of $A^n$ is covered by exactly one of the $L$ windows $u_iu_{i+1}\cdots u_{i+n-1}$ (indices modulo $L$). Chen, Kitaev, M\"utze and Sun \cite{CKMS17} introduced universal partial words, linear and cyclic; Goeckner et al.\ \cite{GGH18} studied them over larger alphabets; Fillmore, Goeckner, Kirsch, Martin and McGinnis \cite{FGKMM} named the cyclic objects upcycles, found the first ones with $n=8$, and proved a series of non-existence results. By \cite[Lemma~14]{CKMS17} the wildcards of an upcycle are $n$-periodic, so every window contains the same number $d$ of them, the \emph{diamondicity}, and $L=a^{n-d}$ \cite[Section~2]{FGKMM}; we speak of an $(n,a,d)$ upcycle. An upcycle is \emph{nontrivial} if it contains a wildcard and a letter. The only upcycle without a letter is $(\D)$, with $d=n$ and $L=1$; the upper bounds on $d$ quoted or proved below concern upcycles that contain a letter.

Before the preprints discussed below, all known nontrivial upcycles had $d=1$ and an even alphabet: $(4,2k,1)$ \cite[Theorem~5.2]{GGH18} (cyclic by \cite[Theorem~4.8]{GGH18} for $k\ge2$, and for $k=1$ by the remark after \cite[Example~5.3]{GGH18}) and $(8,2k,1)$ \cite[Theorem~3.1 and Corollary~5.3]{FGKMM}. Fillmore et al.\ ask whether upcycles with $d>1$ exist \cite[Question~9.2]{FGKMM}, and close their non-existence section with a table of the triples $(n,a,d)$, $4\le n\le12$, that their results leave open \cite[Table~4]{FGKMM}. Carey, Kearney, Kirsch and Popescu remark that it is not known whether any upcycle exists over an alphabet of odd size \cite[Section~6]{CKKP}.

\paragraph{Recent unrefereed preprints.} He \cite[Theorem~2]{He26} states that for every even $a\ge4$ and every $d\ge1$ there is a nontrivial upcycle with window length $4d$ and diamondicity $d$ over an alphabet of $a$ letters; these are the first examples with more than one wildcard per window that we know of. The record is no longer available. For $d=1$, a GitHub repository \cite{Pu26} and Correia \cite{Co26} give binary upcycles for every $n=2^k$, $k\ge2$. Budnitz \cite[Theorem~1]{Bu26a} proves that for $s\ge2$ and $d\ge1$ a binary upcycle with window length $sd$ and $d$ wildcards at distance $s$ exists if and only if $s$ is a power of two, $s\ge4$ and $(s,d)\ne(4,2)$. Two further manuscripts of Budnitz overlap with this paper: \cite{Bu26b} excludes binary upcycles with $n=8$ and $d\ge2$, where $d=3$ is a case of Theorem~\ref{thm:B}, and \cite{Bu26c} excludes $(5,5,1)$, a case of Theorem~\ref{thm:C}. We claim no priority for these two cases.

\subsection*{Results}

\begin{theorem}\label{thm:B}
Let $a\ge2$. There is no $(n,a,d)$ upcycle with
\[
(n,d)\in\{(6,2),(7,3),(8,3),(9,4),(10,4),(10,5),(11,5),(12,6)\}.
\]
\end{theorem}

Fillmore et al.\ define $D(n)$ as the least $d$ such that every word in $\{\bullet,\D\}^n$ with at least $d$ wildcards is curtained (Definition~\ref{def:curtain}) and prove $d\le D(n)-1$ for every upcycle \cite[Definition~8.8 and Lemma~8.9]{FGKMM}; their Table~3 gives $D(6),\dots,D(12)=3,4,4,5,6,6,7$. Theorem~\ref{thm:B} excludes $d=D(n)-1$ for $6\le n\le12$ and also $d=D(10)-2=4$:

\begin{corollary}\label{cor:Dn}
Every upcycle with window length $6\le n\le12$ has $d\le D(n)-2$, and every upcycle with $n=10$ has $d\le3$.
\end{corollary}

The bound is sharp at $n=8$, where an $(8,4,2)$ upcycle exists \cite[Theorem~2]{He26}; one is given in the supplementary material (Section~\ref{sec:cert}); at $n=4$ it fails, since $D(4)=2$ and $(4,2,1)$ upcycles exist. The proof of Theorem~\ref{thm:B} (Section~\ref{sec:tree}) fixes the window that covers a constant word, names letters by first occurrence, and fills positions outwards until one of two tests fires; both tests are proved sound, and the finite case trees are given as certificates. The first test contains the argument of \cite[Theorem~8.4]{FGKMM}; the second excludes frames that, apart from the binary case $(8,2,3)$ treated in \cite{Bu26b}, no result known to us excludes for the alphabet sizes of Table~\ref{tab:4}.

\begin{theorem}\label{thm:C}
There is no $(9,3,3)$ upcycle and no $(5,5,1)$ upcycle.
\end{theorem}

Theorem~\ref{thm:C} is computer-assisted. For $(9,3,3)$ a propositional encoding of the upcycle property is unsatisfiable for each of the $7$ classes of frames, with proofs in DRUP format that pass an independent checker. For $(5,5,1)$ we prove that the windows of a one-wildcard upcycle satisfy a system of exact-cover and balance conditions (Proposition~\ref{prop:layers}), and a propositional formula with $3125$ variables, each of whose clauses follows from one of these conditions, is unsatisfiable, again with a DRUP proof that passes the same checker.

\begin{corollary}\label{cor:odd}
Every nontrivial upcycle over an alphabet of odd size has length at least $2187=3^7$, and length $2187$ is possible only for $(n,a,d)=(9,3,2)$.
\end{corollary}

Whether a nontrivial upcycle over an odd alphabet exists remains open; $(9,3,2)$ is the first undecided case.

\begin{remark}\label{rem:constr}
The supplementary material also contains a proof, formalized in Lean, that for every $d\ge3$ there is a binary upcycle with window length $4d$ and diamondicity $d$ whose wildcards are exactly the positions $0\bmod4$. As in \cite{He26} and \cite{Bu26a}, the eight windows of a $(4,2,1)$ upcycle, here $(\D100\D011)$, are lifted by a function on the columns of a window; the function comes from a spanning tree on the cycles of the complemented cycling register. The statement is a case of \cite[Theorem~1]{Bu26a}, and we claim no priority for it.
\end{remark}

Section~\ref{sec:cert} describes the certificates and programs, Section~\ref{sec:table} updates \cite[Table~4]{FGKMM}, and Section~\ref{sec:open} lists open questions. Statement numbers of \cite{FGKMM} refer to arXiv:2310.13067v3.

\section{Preliminaries}\label{sec:prelim}

Indices of cyclic words of length $L$ are taken modulo $L$, and we often read a cyclic word as an $L$-periodic sequence indexed by $\Z$. The window of $u$ at $i$ is $u_i\cdots u_{i+n-1}$; its \emph{places} are $0,\dots,n-1$. Two windows at positions $i\not\equiv j\pmod L$ are \emph{distinct}; in an upcycle distinct windows cover disjoint sets of words.

\begin{lemma}\label{lem:agree}
Two partial words $x,y$ of length $n$ cover a common word if and only if $x_j=y_j$ for every place $j$ at which both $x_j$ and $y_j$ are letters.
\end{lemma}

\begin{proof}
If the condition holds, the word $w$ with $w_j=x_j$ where $x_j\in A$, $w_j=y_j$ where $x_j=\D\ne y_j$, and $w_j=0$ elsewhere is covered by both. The converse is clear.
\end{proof}

\paragraph{Frames.} Let $u$ be an $(n,a,d)$ upcycle, viewed as a sequence on $\Z$. By \cite[Lemma~14]{CKMS17}, $u_k=\D$ implies $u_{k+n}=\D$; applying this $L-1$ times and using $L$-periodicity also gives $u_{k-n}=\D$. Hence $\{k\in\Z:u_k=\D\}$ is a union of residue classes modulo $n$, and we call the corresponding $d$-subset $F\subseteq\Z_n$ the \emph{frame} of $u$ (relative to the indexing). The window at $q$ has a wildcard at place $j$ if and only if $q+j\bmod n\in F$; we say that it has \emph{class} $q\bmod n$, and we write $\Pi_r=\{j: r+j\bmod n\notin F\}$ for the set of letter places of a window of class $r$. Rotating $u$ by $s$ replaces $F$ by $F-s$, reversing it replaces $F$ by $-F$ up to a shift, and permuting the letters keeps $F$; all three operations map upcycles to upcycles \cite[Section~2]{FGKMM}. The \emph{frame period} is the least $m\ge1$ with $F+m=F$ in $\Z_n$, that is, the least period of the frame word, the word in $\{\bullet,\D\}^n$ with $\D$ exactly at the places in $F$, read cyclically \cite[Definition~8.1]{FGKMM}.

\begin{definition}[{\cite[Definition~8.3]{FGKMM}}]\label{def:curtain}
A word $f\in\{\bullet,\D\}^n$ is $k$-curtained ($1\le k\le n$) if for each $1\le i\le k$ either $f_i=\D$ or $f_{n-k+i}=\D$ (positions $1,\dots,n$); it is curtained if it is $k$-curtained for some $k$.
\end{definition}

We use the following results of Fillmore et al.: the frame period $m$ of an $(n,a,d)$ upcycle divides $\gcd(a^{n-d},n)$ \cite[Theorem~8.2]{FGKMM}, quoting \cite{GGH18}; every nontrivial upcycle has frame period at least $4$ \cite[Corollary~8.13]{FGKMM}; if the frame is $p^s$ for a word $p$, then $d\le(D(n/s)-1)s$ \cite[Lemma~8.9]{FGKMM}; in a nontrivial upcycle the frame of the window that covers a constant word is not curtained \cite[Theorem~8.4]{FGKMM}; from an $(n,a,d)$ upcycle one can construct an $(n,ak,d)$ upcycle for every $k\ge1$ \cite[Corollary~5.2]{FGKMM}, with no divisibility hypothesis; and $d<n-\sqrt{n-7/4}-1/2$ for every upcycle, a bound of Goeckner et al.\ quoted in \cite[Remark~8.12]{FGKMM}. The values of $D$ are tabulated for $n\le39$ in \cite[Table~3]{FGKMM}.

\section{The anchored case tree}\label{sec:tree}

In this section $a\ge2$ is arbitrary and $u$ is an $(n,a,d)$ upcycle of length $L=a^{n-d}$, viewed as an $L$-periodic sequence on $\Z$.

\paragraph{Normal form.} Exactly one window covers the constant word $0^n$, and all its letters are $0$. Rotating $u$, we may assume that this window, the \emph{anchor}, starts at position $0$. The frame $F\subseteq\Z_n$ is then a $d$-subset, and the anchor has its wildcards at the places in $F$. Positions are filled in the order
\[
p_0=n,\ p_1=-1,\ p_2=n+1,\ p_3=-2,\ \dots,
\]
alternately right and left, so that after $t$ steps the filled interval is $I_t=[-\lfloor t/2\rfloor,\ n-1+\lceil t/2\rceil]$, of length $n+t$. The letters occurring in $u$ are renamed by first occurrence along the order $0,1,\dots,n-1,p_0,p_1,\dots$: the letter $0$ keeps the label $0$, and each letter seen for the first time receives the next unused label. The \emph{state} $\sigma_t$ is the string of labels and wildcards that $u$ shows on $I_t$. A window at $i$ with $[i,i+n-1]\subseteq I_t$ is \emph{complete} in $\sigma_t$.

\paragraph{The tree.} For a $d$-subset $F\subseteq\Z_n$, the \emph{anchored tree} $\mathcal T_F$ has as root the string on $[0,n-1]$ with $\D$ at the places in $F$ and $0$ elsewhere. The children of a node with interval $I_t$ are obtained by filling $p_t$: with $\D$ if $p_t\bmod n\in F$, and otherwise with each label $0,1,\dots,K$, where $K$ is the number of labels already used. By induction on $t$, the state $\sigma_t$ of $u$ is a node of $\mathcal T_F$ at depth $t$ for the frame $F$ of $u$. The tree does not depend on $a$; a node with more than $a$ labels is never a state.

\paragraph{The two tests.} Let $s$ be a node with interval $I$, and let $\Lambda$ be the set of labels occurring in $s$.
\begin{itemize}
\item[(C)] A \emph{conflict} is a pair of complete windows at positions $i\ne j$ of $I$ that agree at every place where both have a letter.
\item[(W)] A \emph{dead word} is a word $w\in\Lambda^n$, covered by no complete window of $s$, together with positions $b_0,\dots,b_{n-1}$ of complete windows $X_0,\dots,X_{n-1}$ such that, for every class $r\in\Z_n$, $X_r$ agrees with $w$ at every place $j\in\Pi_r$ at which $X_r$ has a letter.
\end{itemize}

\begin{lemma}[Soundness]\label{lem:sound}
Let $u$ be an $(n,a,d)$ upcycle in normal form and $\sigma_t$ its state with $|I_t|\le a^{n-d}$. Then $\sigma_t$ has no conflict and no dead word.
\end{lemma}

\begin{proof}
Since $|I_t|\le L$, the positions of $I_t$ are distinct modulo $L$, and complete windows at different positions of $I_t$ are distinct windows of $u$. Labels stand for distinct letters, so agreement of labels is agreement of letters.

(C) Two distinct windows of $u$ that agree wherever both have a letter cover a common word by Lemma~\ref{lem:agree}, contradicting exact cover.

(W) Replacing each label of $w$ by its letter gives a word $w'\in A^n$, since every label in $\Lambda$ stands for a letter. Some window $V$ of $u$, at a position $q$, covers $w'$; let $r=q\bmod n$. The letter places of $V$ are exactly $\Pi_r$, and $V$ agrees with $w'$ there. If $q\equiv b_r\pmod L$, then $V=X_r$ is a complete window that covers $w'$, contrary to the choice of $w$. Otherwise $V$ and $X_r$ are distinct windows; at every place where both have a letter, the place lies in $\Pi_r$, $V$ equals $w'$ there, and so does $X_r$. By Lemma~\ref{lem:agree} they cover a common word, contradicting exact cover.
\end{proof}

Neither test depends on $a$; soundness needs only $|I_t|\le a^{n-d}$, not $n\mid a^{n-d}$ or a bound on the number of labels.

\begin{definition}\label{def:closed}
A \emph{certificate} for $(n,d)$ is a finite set of nodes of the trees $\mathcal T_F$, $F$ ranging over all $d$-subsets of $\Z_n$, each with a conflict or a dead word, such that every infinite path from the root of every $\mathcal T_F$ contains a certified node. Its \emph{span} is the largest interval length of a certified node.
\end{definition}

\begin{proposition}\label{prop:tree}
If there is a certificate for $(n,d)$ of span $S$, then no $(n,a,d)$ upcycle exists for any $a$ with $a^{n-d}\ge S$.
\end{proposition}

\begin{proof}
Bring an $(n,a,d)$ upcycle into normal form, with frame $F$. Its states $\sigma_0,\sigma_1,\dots$ follow a path of $\mathcal T_F$, which meets a certified node $\sigma_t$ with $|I_t|\le S\le a^{n-d}$. The certified conflict or dead word of $\sigma_t$ contradicts Lemma~\ref{lem:sound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
For each of the eight pairs $(n,d)$ a certificate has been computed and checked (Section~\ref{sec:cert}); its span $S$ is $14$, $11$, $18$, $15$, $24$, $16$, $20$, $19$ for $(6,2)$, $(7,3)$, $(8,3)$, $(9,4)$, $(10,4)$, $(10,5)$, $(11,5)$, $(12,6)$ respectively. In every case $S\le2^{n-d}\le a^{n-d}$ for all $a\ge2$, and Proposition~\ref{prop:tree} applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:Dn}]
By \cite[Lemma~8.9]{FGKMM}, $d\le D(n)-1$; Theorem~\ref{thm:B} excludes $d=D(n)-1$ for $6\le n\le12$ (the values $D(n)-1=2,3,3,4,5,5,6$), and $d=4$ for $n=10$.
\end{proof}

\paragraph{A worked instance.} The certificate for $(7,3)$ has $120$ certified nodes over the $35$ frames. We follow the frame $F=\{1,3,4\}$, whose anchor $0\D0\D\D00$ is not curtained, so that \cite[Theorem~8.4]{FGKMM} does not apply. The window of class $r$ has letter places $\Pi_r=\{j:r+j\bmod7\notin F\}$; for instance $\Pi_0=\{0,2,5,6\}$. Table~\ref{tab:73} lists the tree; a node is written by its interval and its string.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
interval&string&certificate\\\hline
$[0,7]$&$\mathtt{0\D0\D\D00\,0}$&(C) windows at $0,1$\\
$[-1,7]$&$\mathtt{0\,0\D0\D\D00\,1}$&(C) windows at $0,-1$\\
$[-2,8]$&$\mathtt{0\,1\,0\D0\D\D00\,1\,\D}$&(C) windows at $0,-2$\\
$[-2,8]$&$\mathtt{1\,1\,0\D0\D\D00\,1\,\D}$&(W) $w=0100001$\\
$[-2,8]$&$\mathtt{2\,1\,0\D0\D\D00\,1\,\D}$&(W) $w=0100001$\\
$[-2,8]$&$\mathtt{0\,2\,0\D0\D\D00\,1\,\D}$&(C) windows at $0,-2$\\
$[-2,8]$&$\mathtt{1\,2\,0\D0\D\D00\,1\,\D}$&(W) $w=0200001$\\
$[-2,8]$&$\mathtt{2\,2\,0\D0\D\D00\,1\,\D}$&(W) $w=0200001$\\
$[-2,8]$&$\mathtt{3\,2\,0\D0\D\D00\,1\,\D}$&(W) $w=0200001$
\end{tabular}
\caption{The anchored tree of $(7,3)$ for the frame $\{1,3,4\}$, as recorded in the certificate. In all (W) lines the windows $X_0,\dots,X_6$ start at $b=(1,-2,0,1,0,0,2)$.}\label{tab:73}
\end{table}

The first filled position, $7\equiv0$, receives a letter. If it is $0$, the windows at $0$ and $1$, namely $0\D0\D\D00$ and $\D0\D\D000$, agree at all common letter places (places $5$ and $6$), a conflict: both windows cover $0^7$. So position $7$ carries the new label $1$. Position $-1\equiv6$ receives $0$, $1$ or $2$; the label $0$ gives the conflict between $0\D0\D\D00$ and $00\D0\D\D0$. Position $8\equiv1$ is a wildcard, and position $-2\equiv5$ receives a label. With the label $0$ at $-2$ the windows at $-2$ and $0$ conflict. In the remaining five branches no two complete windows conflict, but the word $w=0\,\lambda\,00001$, where $\lambda\in\{1,2\}$ is the label at position $-1$, is dead. Take the branch $\mathtt{1\,1\,0\D0\D\D00\,1\,\D}$, so $w=0100001$. The complete windows start at $-2,\dots,2$; they are $110\D0\D\D$, $10\D0\D\D0$, $0\D0\D\D00$, $\D0\D\D001$ and $0\D\D001\D$, and none covers $w$ (they differ from $w$ at places $0$, $0$, $6$, $1$ and $5$ respectively). For the class $r=0$, with $\Pi_0=\{0,2,5,6\}$, the window $X_0$ at $b_0=1$, namely $\D0\D\D001$, has letters at places $1,4,5,6$; the common places are $5,6$, where both $X_0$ and $w$ read $0,1$. The other six classes are checked in the same way. By Lemma~\ref{lem:sound} the window of $u$ covering $w$ would share a word with one of the $X_r$, so this branch is impossible. The deepest branches of this frame end at depth $4$, with interval length $11$; the span of the whole $(7,3)$ certificate is $11$.

\paragraph{Relation to Fillmore et al.} If the anchor frame is $k$-curtained, the anchor and the window $k$ places to its right (or left) cover a common word, by the construction in the proof of \cite[Theorem~8.4]{FGKMM}; in the tree this is a conflict between the anchor and that window, whatever letters have been filled in. In the computed trees the conflict test alone closes exactly the frames $F$ whose anchor is curtained (checked up to span $3n$ for $(6,2)$, $(7,3)$, $(8,3)$, $(9,4)$ and $(10,5)$), so the tree re-proves the corresponding cases of \cite[Theorem~8.4, Lemma~8.9, Corollaries~8.13 and~8.14]{FGKMM}. The remaining frames, those with an uncurtained anchor, number $4$, $2$, $12$, $8$, $40$, $4$, $38$, $30$ for the eight pairs of Theorem~\ref{thm:B}; for them the dead-word test is needed.

\section{The cases \texorpdfstring{$(9,3,3)$ and $(5,5,1)$}{(9,3,3) and (5,5,1)}}\label{sec:layers}

\paragraph{One wildcard per window.} Let $u$ be an $(n,a,1)$ upcycle. Its wildcards form one residue class modulo $n$, and this class is invariant under translation by $L=a^{n-1}$, so $n\mid L$. For $0\le k\le n-1$ let $F_k\subseteq A^{n-1}$ be the set of letter words (the window with its wildcard deleted) of the windows whose wildcard is at place $k$, and for $w\in A^n$ let $\delta_k(w)$ be $w$ with the letter at place $k$ deleted.

\begin{proposition}\label{prop:layers}
The sets $F_0,\dots,F_{n-1}$ of an $(n,a,1)$ upcycle satisfy
\begin{itemize}
\item[(a)] for every $w\in A^n$, exactly one $k$ has $\delta_k(w)\in F_k$;
\item[(b)] for $1\le k\le n-1$ and every $m\in A^{n-2}$, $\#\{c\in A:cm\in F_k\}=\#\{c\in A:mc\in F_{k-1}\}$.
\end{itemize}
\end{proposition}

\begin{proof}
A window with its wildcard at place $k$ and letter word $f$ covers exactly the words $w$ with $\delta_k(w)=f$. Two windows with the wildcard at the same place and the same letter word would cover the same words, so the windows with wildcard at place $k$ correspond bijectively to $F_k$, and the number of windows covering $w$ is $\#\{k:\delta_k(w)\in F_k\}$; exact cover gives (a). For (b), if the window at $i$ has its wildcard at place $k\ge1$, the window at $i+1$ has it at place $k-1$, and its letter word is that of the window at $i$ without the first letter, followed by the letter $u_{i+n}$. The shift $i\mapsto i+1$ is a bijection from the windows with wildcard at place $k$ to those with wildcard at place $k-1$, and it maps a window with letter word $cm$ to one with letter word $mc'$. Counting the windows with a given $m$ on both sides, and using the bijections with $F_k$ and $F_{k-1}$, gives (b).
\end{proof}

For $a=2$ these conditions appear, in a different indexing, in He \cite[Section~3.1]{He26}.

\paragraph{The formula for $(5,5,1)$.} Introduce a variable $x_{k,f}$ for each $k\in\{0,\dots,4\}$ and $f\in\Z_5^4$, meaning $f\in F_k$: $5\cdot5^4=3125$ variables. For each $w\in\Z_5^5$, condition (a) gives one clause $\bigvee_kx_{k,\delta_k(w)}$ and the $\binom52$ clauses $\neg x_{k,\delta_k(w)}\vee\neg x_{k',\delta_{k'}(w)}$. For each $k\in\{1,\dots,4\}$ and $m\in\Z_5^3$, condition (b) is an equation $\sum_cx_{k,cm}=\sum_cx_{k-1,mc}$ between two sums of five variables; writing $X$ and $Y$ for the two sets of variables, it implies, for every $0\le j\le4$, every $(j+1)$-subset $S$ of $X$ and every $(5-j)$-subset $T$ of $Y$, the clause $\neg\bigwedge S\vee\bigvee T$ (at least $j+1$ true on one side forces at least $j+1$ true on the other), and the same with $X$ and $Y$ exchanged. This gives $3125\cdot11=34{,}375$ clauses from (a) and $500\cdot2\cdot210=210{,}000$ from (b), $244{,}375$ in all, with no auxiliary variables. Every clause is a consequence of (a) or (b), so by Proposition~\ref{prop:layers} the values $x_{k,f}=[f\in F_k]$ of a $(5,5,1)$ upcycle satisfy the formula.

\paragraph{The formula for $(9,3,3)$.} Let $F$ be a $3$-subset of $\Z_9$ and $L=3^6=729$. The formula describes a cyclic word $u$ of length $L$ over $\Z_3\cup\{\D\}$ with $u_p=\D$ exactly for $p\bmod9\in F$. Its variables are $x_{p,c}$ (the letter at the letter position $p$ is $c$), $y_{q,f}$ (the window at $q$ has the letter word $f\in\Z_3^6$, that is, the window with its wildcards deleted) and $z_{r,f}$ (some window of class $r\in\Z_9$ has the letter word $f$), together with auxiliary variables (a sequential counter) that encode the condition that at most one of the $y_{q,f}$ with $q$ in a given class holds. Its clauses say that every letter position has exactly one letter; that $y_{q,f}$ holds if and only if the letters of the window at $q$ are those of $f$; that $z_{r,f}$ holds if and only if $y_{q,f}$ holds for some $q\equiv r\pmod9$, and for at most one such $q$; that for every $w\in\Z_3^9$ exactly one $r\in\Z_9$ has $z_{r,f}$ for the word $f$ of the letters of $w$ at the places in $\Pi_r$; and that $y_{q,000000}$ holds for some $0\le q<9$. A $(9,3,3)$ upcycle with frame $F$ satisfies all of them, with suitable values of the auxiliary variables, after a suitable rotation by a multiple of $9$, which keeps the frame: two windows of the same class with the same letter word would cover the same words, every word is covered by exactly one window, and the window that covers $0^9$ can be brought to a position in $[0,9)$.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
\emph{$(9,3,3)$.} By rotation and reversal the frame may be taken from the $7$ classes of $3$-subsets of $\Z_9$ under rotation and reflection. For one frame of each class the formula above is unsatisfiable; the seven refutations, in DRUP format, have been produced by a SAT solver and verified by an independent checker (Section~\ref{sec:cert}). Hence no $(9,3,3)$ upcycle exists. \emph{$(5,5,1)$.} The formula for this case is unsatisfiable as well, with a refutation in DRUP format verified by the same checker (Section~\ref{sec:cert}). Hence no $(5,5,1)$ upcycle exists.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:odd}]
Let $u$ be a nontrivial $(n,a,d)$ upcycle with $a$ odd, $L=a^{n-d}$, and frame period $m$. By \cite[Theorem~8.2]{FGKMM}, $m$ divides $\gcd(a^{n-d},n)$, so $m$ is odd, every prime factor of $m$ divides $a$, and $m\mid n$; by \cite[Corollary~8.13]{FGKMM}, $m\ge5$. The frame is $p^{n/m}$ with $|p|=m$, so \cite[Lemma~8.9]{FGKMM} gives $d\le(D(m)-1)n/m$ and hence
\[
n-d\ \ge\ \frac nm\,e(m),\qquad e(m)=m-D(m)+1.
\]
From \cite[Table~3]{FGKMM}: $e(5)=4$, $e(7)=4$, $e(9)=5$, and $e(m)\ge6$ for odd $11\le m\le39$; for $m\ge41$ we have $n\ge41$, and \cite[Remark~8.12]{FGKMM} gives $n-d>\sqrt{n-7/4}+1/2$, so $n-d\ge7$, and $n-d\ge10$ if $n\ge81$. If $L<2187$, then $a=3$ and $n-d\le6$, or $a=5$ and $n-d\le4$, or $a\ge7$ and $n-d\le3$ (as $5^5$, $7^4$ and $9^4$ exceed $2187$). The last case contradicts $n-d\ge4$. If $a=5$, $m$ is a power of $5$; $m=25$ gives $n-d\ge e(25)=9$ and $m\ge125$ gives $n-d\ge7$, so $m=5$, and $n-d\ge4n/5$ with $n-d\le4$ forces $(n,d)=(5,1)$, excluded by Theorem~\ref{thm:C}. If $a=3$, $m$ is a power of $3$ and $m\ge9$; $m=27$ gives $n-d\ge9$ and $m\ge81$ gives $n-d\ge7$, so $m=9$, and $n-d\ge5n/9$ with $n-d\le6$ forces $n=9$ and $d\in\{3,4\}$, excluded by Theorems~\ref{thm:C} and~\ref{thm:B}. So $L\ge2187$. If $L=2187=3^7$, then $a=3$ (since $n-d\ge4$) and $n-d=7$; then $m=27$ ($n-d\ge9$) and $m\ge81$ ($n-d\ge10$) are impossible, so $m=9$, and $5n/9\le7$ gives $n=9$, so $(n,a,d)=(9,3,2)$.
\end{proof}

\section{Certificates and programs}\label{sec:cert}

The supplementary material contains the programs and data listed below. File names refer to the package; each item says what it checks and how.

\paragraph{Theorem~\ref{thm:B}.} The program \texttt{anchored\_tree/anchored\_tree.go} builds the anchored trees for all $\binom nd$ frames and writes one certificate per pair, \texttt{certificates/tree\_$n$\_$d$.txt}. Each line is a certified node: the frame (a string over $\{\texttt{.},\texttt{*}\}$ with \texttt{*} at the places in $F$), the left end of the interval, the string of labels and wildcards, and then either \texttt{C} $i$ $j$ (a conflict between the windows at $i$ and $j$) or \texttt{W} $w$ $b_0\cdots b_{n-1}$ (a dead word with the positions of the windows $X_r$). The checker \texttt{check\_tree\_certificate.py}, a Python program of about $80$ lines written separately from the tree builder, walks every tree from the root in the fill order of Section~\ref{sec:tree}, treats a node with a certificate line as a leaf and verifies its witness against the definitions (C) and (W), expands every other node, and fails if a branch reaches length $4n$ without a certified node. It performs no search: every witness is read from the file. Table~\ref{tab:cert} lists the certificates; each is checked in under a second, while building the trees took from a fraction of a second up to $392$\,s for $(12,6)$. As controls, replaying five real upcycles through the tree program, among them a $(12,2,3)$ and a $(16,2,4)$ upcycle (\texttt{words/example\_12\_2\_3.txt} and \texttt{words/binary\_d4.txt}), fires neither test, and the checker rejects a certificate from which one line has been removed and a certificate in which one witness has been altered.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrrrr}
$(n,d)$&frames&lines&(C) leaves&(W) leaves&span&labels&size\\\hline
$(6,2)$&15&166&82&84&14&6&6.1 KB\\
$(7,3)$&35&120&110&10&11&5&3.5 KB\\
$(8,3)$&56&723&365&358&18&7&32 KB\\
$(9,4)$&126&702&615&87&15&6&26 KB\\
$(10,4)$&210&7439&2321&5118&24&9&459 KB\\
$(10,5)$&252&981&904&77&16&6&36 KB\\
$(11,5)$&462&4666&3630&1036&20&7&216 KB\\
$(12,6)$&924&5933&4951&982&19&7&273 KB
\end{tabular}
\caption{The certificates of Theorem~\ref{thm:B}: number of frames, certified nodes (lines), leaves closed by each test, span (largest interval length), largest number of labels, and file size. In every row the span is at most $2^{n-d}$.}\label{tab:cert}
\end{table}

\paragraph{Theorem~\ref{thm:C}, $(9,3,3)$.} The program \texttt{frame\_sat.py} writes the formula of Section~\ref{sec:layers} for a given frame. The program \texttt{frame\_classes.py} confirms that the frames $\{0,1,2\}$, $\{0,1,3\}$, $\{0,1,4\}$, $\{0,1,5\}$, $\{0,2,4\}$, $\{0,2,5\}$ and $\{0,3,6\}$ represent the $7$ classes. For each of them the formula, in DIMACS format, has $1{,}064{,}340$ variables and $6{,}556{,}384$ clauses ($120$\,MB); the formulas are not shipped, but are identified by their SHA-256 in \texttt{certificates/frame\_9\_3\_3/SHA256SUMS.txt}. The shipped DRUP refutations (\texttt{certificates/frame\_9\_3\_3/}), produced by Glucose~4 through PySAT, have $16$ to $343$ lemmas and at most $31$\,KB; Glucose~4 regenerates the one for $\{0,1,2\}$ byte for byte, and the checker \texttt{rup\_check} described below accepts each in at most $9$\,s and rejects the refutation for $\{0,3,6\}$ when it is checked against the formula for $\{0,1,2\}$. CaDiCaL~1.5.3 also reports the class of $\{0,1,2\}$ unsatisfiable. As a control, the same encoding finds a $(4,4,1)$ upcycle, which passes the definition check of \texttt{check\_upcycle.py}.

\paragraph{Theorem~\ref{thm:C}, $(5,5,1)$.} The generator \texttt{layer\_cnf.py} (its formula part is about twenty-five lines) writes the formula of Section~\ref{sec:layers} in DIMACS format, \texttt{certificates/layer\_5\_5.cnf} ($3125$ variables, $244{,}375$ clauses, $7.5$\,MB). The SAT solver Glucose~4 (through PySAT) reports it unsatisfiable in a few seconds and produces a refutation in DRUP format; the shipped refutation \texttt{certificates/layer\_5\_5.drup} has $41{,}431$ lines, of which $23{,}701$ are lemmas and the rest deletions ($5.7$\,MB). The checker \texttt{rup\_check/rup\_check.go}, a forward reverse-unit-propagation checker of under $300$ lines written separately from the solvers, verifies that every lemma of the proof follows by unit propagation from the formula and the earlier lemmas and that propagation at the root reaches a conflict; it ignores deletion lines, which only keeps implied clauses and so remains sound. It accepts the shipped proof, and the one that Glucose regenerates, in under $8$\,s each, and rejects a truncated proof, an empty proof and a proof for a different formula. Any DRUP checker can be used instead. As controls, the generator's formulas for $(n,a)=(4,2)$, $(4,4)$, $(4,6)$ and $(8,2)$ are satisfied by the sets $F_0,\dots,F_{n-1}$ of real upcycles (no clause falsified) and the formula for $(3,3)$ is unsatisfiable, in accordance with the non-existence for $n\le3$ \cite{GGH18}. The non-existence of $(5,5,1)$ upcycles therefore rests on Proposition~\ref{prop:layers}, the generator, the proof file and a RUP checker; we have no human-readable proof.

\paragraph{Binary window length $8$.} The case $(8,2,2)$, excluded in \cite{Bu26b} and not covered by Theorem~\ref{thm:B}, was confirmed over all $28$ frames by two exhaustive searches written independently of each other from the definition, \nolinkurl{exhaustive_search/exhaustive_search.go} and \texttt{search\_n8.py}, and by a SAT encoding, \texttt{sat\_n8.py}, which is unsatisfiable for all $28$ frames under Glucose~4 and MiniSat~2.2. There is no proof certificate for these runs.

\paragraph{An $(8,4,2)$ upcycle.} The program \nolinkurl{build_8_4_2.py} builds the $(8,4,2)$ upcycle \nolinkurl{words/example_8_4_2.txt}, of length $4096$, as an Euler circuit, by a column lift of the cycle $(001\D110\D)$ as in \cite{He26}. The programs \texttt{check\_upcycle.py} and \texttt{verify\_upcycle.py}, written independently of each other from the definition, confirm that it covers each of the $65{,}536$ words exactly once.

\paragraph{Formalization.} The folder \texttt{lean/} contains a formalization in Lean~4 \cite{Lean} with Mathlib \cite{Mathlib}, with no unproved steps (\texttt{sorry}). It defines upcycles and proves the periodicity of the wildcards \cite[Lemma~14]{CKMS17}, the identity $L\,a^d=a^n$, and Lemma~\ref{lem:sound} and Proposition~\ref{prop:tree} for a certificate checker written in Lean, which, evaluated as compiled code (\texttt{native\_decide}), accepts the eight certificates; this gives Theorem~\ref{thm:B}. It also contains the proof of the existence statement in Remark~\ref{rem:constr}, checked by the Lean kernel. Theorem~\ref{thm:C} is not formalized.

\section{The table of undecided cases}\label{sec:table}

Table~\ref{tab:4} updates \cite[Table~4]{FGKMM}. Its rows are those of the original table, which lists for each $4\le n\le12$ the alphabet sizes $a$ and diamondicities $d$ not excluded by the results of \cite[Section~8]{FGKMM}; there, only $(4,2k,1)$ and $(8,2k,1)$ were known to exist. In the row $n=12$, the conditions of \cite[Theorem~8.2, Corollaries~8.13 and~8.14, Lemma~8.9]{FGKMM} leave $a=6k$, not only $a=12k$, with $d\le6$: for $6\mid a$ and $d\le10$ the frame period divides $\gcd(a^{12-d},12)=12$. An entry without a condition on $k$ holds for every $a$ in its row.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lll|l|l|l}
$n$&$a$&$d$&excluded&exists&open\\\hline
4&$2k$&1&&all $k$ \cite{CKMS17,GGH18}&\\
5&$5k$&1&$k=1$ (Thm.~\ref{thm:C})&&$k\ge2$\\
6&$6k$&$\le2$&$d=2$ (Thm.~\ref{thm:B})&&$d=1$\\
7&$7k$&$\le3$&$d=3$ (Thm.~\ref{thm:B})&&$d=1,2$\\
8&$2k$&$\le3$&$d=3$ (Thm.~\ref{thm:B});&$d=1$: all $k$ \cite{FGKMM};&\\
&&&$d=2$, $k=1$ \cite{Bu26b}&$d=2$: $k\ge2$ \cite{He26}&\\
9&$3k$&$\le4$&$d=4$ (Thm.~\ref{thm:B});&&$d=1,2$;\\
&&&$d=3$, $k=1$ (Thm.~\ref{thm:C})&&$d=3$: $k\ge2$\\
10&$10k$&$\le5$&$d=4,5$ (Thm.~\ref{thm:B})&&$d\le3$\\
&$5k$, $k$ odd&2&&&all\\
11&$11k$&$\le5$&$d=5$ (Thm.~\ref{thm:B})&&$d\le4$\\
12&$6k$&$\le6$&$d=6$ (Thm.~\ref{thm:B})&$d=3$: all $k$ \cite{Bu26a}&$d=1,2,4,5$\\
&$2k$, $3\nmid k$&3&&all $k$ \cite{Bu26a}&
\end{tabular}
\caption{The cases of \cite[Table~4]{FGKMM}, with $n=12$, $a=6k$ in place of $12k$. The entry ``$d=2$: $k\ge2$'' for $n=8$ rests on the unrefereed record \cite[Theorem~2]{He26}, which is no longer available; for even $k$ it also follows from the $(8,4,2)$ upcycle of Section~\ref{sec:cert} and \cite[Corollary~5.2]{FGKMM}. The exclusion of $d=2$, $k=1$ for $n=8$ is from the unrefereed manuscript \cite{Bu26b} and was confirmed by the searches of Section~\ref{sec:cert}. The entries for $n=12$, $d=3$ follow from the binary upcycle of \cite[Theorem~1]{Bu26a} (see also Remark~\ref{rem:constr}) and \cite[Corollary~5.2]{FGKMM}; for even $a\ge4$ they are also stated in \cite[Theorem~2]{He26}.}\label{tab:4}
\end{table}

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item Does a nontrivial upcycle exist over an alphabet of odd size \cite[Section~6]{CKKP}? By Corollary~\ref{cor:odd} it has length at least $2187$.
\item Does a $(9,3,2)$ upcycle exist? It is the shortest candidate over an odd alphabet.
\item Is $d\le D(n)-2$ for every upcycle with $n\ge6$? Corollary~\ref{cor:Dn} proves it for $6\le n\le12$.
\item Is there a human-readable proof of the non-existence of $(5,5,1)$ upcycles? The formula refutes the two conditions of Proposition~\ref{prop:layers} together. Budnitz \cite[Theorem~1]{Bu26c} refutes, also by computer, exact cover together with the condition that every window has a predecessor and a successor.
\end{enumerate}

\section*{Acknowledgements}
Bal\'azs Pej\'o was supported by the J\'anos Bolyai Research Scholarship of the Hungarian Academy of Sciences (BO/00148/26).

\section*{Declaration of generative AI use}
Bal\'azs Pej\'o, working with Claude Opus, found the results of this paper. Claude Opus wrote the arguments, the programs and the text, and Claude Fable and Claude Mythos checked them. The author takes full responsibility for the content of the published article.

\section*{Data availability statement}
The supplementary material, available at \url{https://github.com/pidzso/hp17}, contains the programs and data described in Section~\ref{sec:cert}: the certificates of Theorem~\ref{thm:B} with their checker and the tree builder, the DRUP refutations for the seven frame classes of $(9,3,3)$ with the generator of their formulas and the SHA-256 of each formula, the formula and DRUP refutation for $(5,5,1)$ with their generator and checker, the programs used for binary window length $8$, the $(8,4,2)$ upcycle with its generator and two checkers, and the Lean formalization in the folder \texttt{lean/}. The folder \texttt{long/} contains a longer version of this paper with the full proof of the statement in Remark~\ref{rem:constr}.

\end{document}